\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\input{glyphtounicode}
\hypersetup{
  pdftitle={Lean 4 proofs of the Lu\v{z}ar--Sot\'ak conjectures on 2-homogeneous colorings of cubic graphs},
  pdfauthor={August Norman},
  pdfsubject={Formal verification of Problems 5.1 and 5.2 of arXiv:2511.02892},
  pdfkeywords={graph coloring, cubic graphs, homogeneous coloring, Lean 4, formal verification}
}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem*{lemma}{Bridge lemma}
\newcommand{\pal}{\mathcal C}
\newcommand{\good}{\mathsf{H}_2}
\newcommand{\F}{\mathbb F_3}
\newcommand{\N}{\mathbb N}
\newcommand{\sourcefile}[1]{\href{https://github.com/purritolover/two-homogeneous-cubic/blob/main/#1}{\texttt{#1}}}
\title[The Lu\v{z}ar--Sot\'ak conjectures]{Lean 4 proofs of the Lu\v{z}ar--Sot\'ak conjectures on\\ 2-homogeneous colorings of cubic graphs}
\author{August Norman}
\date{26 December 2026}
\begin{document}
\begin{abstract}
Two conjectures of Borut Lu\v{z}ar and Roman Sot\'ak concern proper vertex colorings in which every open neighborhood has exactly two distinct colors. A Lean 4 development establishes that any finite cubic graph admitting such a coloring admits one with at most four colors, and that only finitely many connected bridgeless cubic graphs, up to isomorphism, fail to admit such a coloring. The second formal theorem asserts the existence of an order bound, without specifying its numerical value. We state the formal results, describe the structural reductions and certificate-based strategy documented during the development, and provide a guide to its archived artifacts. The mathematical work and formalization were AI-generated; a full rebuild has been reported by the project, but independent reproduction and human mathematical review remain pending.
\end{abstract}
\maketitle

\section{Introduction and statements}

All graphs considered here are finite, simple and undirected. Write $N_G(v)$ for the open neighborhood of a vertex $v$ of $G$. For a set of colors $\pal$, let $\good(G,c)$ denote the condition on a map $c:V(G)\to\pal$ given by
\begin{equation}
\label{eq:hom}
  c(u)\ne c(v)\quad(uv\in E(G)),
  \qquad
  |\{c(u):u\in N_G(v)\}|=2\quad(v\in V(G)).
\end{equation}
Such a map is called a \emph{2-homogeneous coloring}. The condition is local but is neither ordinary proper coloring alone nor coloring the square of the graph: at a vertex of a cubic graph exactly one pair among its three neighbors must share a color. A cubic graph means a graph in which every vertex has degree three.

Janicov\'a, Madaras, Sot\'ak and Lu\v{z}ar \cite{JMSL} established the existence of 2-homogeneous colorings with at most six colors for cubic bipartite graphs. The two problems posed more generally in 2025 by Lu\v{z}ar and Sot\'ak \cite[Section~5]{workshop} concern, respectively, a universal four-color bound conditional on existence and the finiteness of the bridgeless obstructions. Hao, Liu and Romaniello \cite{HLR} subsequently proved the four-color bound for all cubic bipartite graphs. The results below address the two problems for the full class of cubic graphs in their stated domains.

\begin{theorem}[Problem 5.1]\label{thm:four}
If a finite cubic graph admits a 2-homogeneous coloring, then it admits a 2-homogeneous coloring using at most four colors.
\end{theorem}

\begin{theorem}[Problem 5.2]\label{thm:finite}
There exists an integer $N\ge 0$ such that every connected bridgeless cubic graph of order greater than $N$ admits a 2-homogeneous coloring.
\end{theorem}

The latter formulation is equivalent to the finiteness assertion in \cite{workshop}, interpreted up to graph isomorphism. Indeed, for each fixed order $n$ there are at most $2^{\binom n2}$ labeled simple graphs on a prescribed $n$-element vertex set, while a finite collection of isomorphism classes has bounded order. No connectedness or bridgelessness hypothesis is imposed in Theorem~\ref{thm:four}.

\begin{corollary}
For all sufficiently large connected bridgeless cubic graphs, there exists a 2-homogeneous coloring using at most four colors.
\end{corollary}

The formal proofs are supplied by the versioned Lean source archive \cite{archive}, with a companion repository \cite{repo}. This article accompanies that proof rather than attempting a self-contained reconstruction of its many computations. In particular, the historical draft states that order greater than 22 suffices in Problem~5.2; the final formal declaration only asserts an existential bound. Neither that numerical value nor an exact classification of exceptional graphs is claimed here.

\section{The formal statements}

\subsection{Encoding and final interface}
The source file \sourcefile{Final.lean} is the authoritative endpoint for the two theorems. Its declarations use Mathlib's \texttt{SimpleGraph V}, with a finite vertex type \texttt{V}, a decidable adjacency relation and the regularity hypothesis \texttt{G.IsRegularOfDegree 3}. The coloring predicate, \texttt{IsHomogeneousColoring}, is defined in \texttt{P51/Reduction.lean} in the release archive. In the corresponding Formal Conjectures definition \cite{fc}, the predicate is the conjunction of inequality of colors on adjacent vertices and cardinality $k$ of the image of each neighbor finset under the coloring. This is precisely \eqref{eq:hom} when $k=2$.

The first declaration is \texttt{P51.homogeneous\_colouring\_four}. Its mathematical type is
\[
 \forall G\text{ finite cubic},\qquad
 (\exists c:V(G)\to\N,\ \good(G,c))
 \ \Longrightarrow\ 
 (\exists d:V(G)\to\{0,1,2,3\},\ \good(G,d)).
\]
Lean's \texttt{Fin 4} is the latter four-element type; the coloring need not be surjective. There is no loss in using natural numbers for the arbitrary-color premise, since a coloring of a finite vertex set has finite image and can be injectively relabeled.

The second declaration, \texttt{P51.homogeneous\_colouring\_bridgeless}, has the type
\[
\begin{split}
 \exists N\in\N\ \forall G\text{ finite simple},\quad
 &|V(G)|>N,\ G\text{ connected, cubic and bridgeless}\\[-2pt]
 &\hspace{1cm}\Longrightarrow\ \exists c:V(G)\to\N,\ \good(G,c).
\end{split}
\]
Bridgelessness in the declaration means that for every adjacent pair $u,v$, the edge $\{u,v\}$ is not a bridge. The quantified bound is existential; the interface exposes no specified numeral.

Both declarations apply their respective assembly theorems, \texttt{final\_5\_1} and \texttt{final\_5\_2}, to \texttt{open\_all}. The latter has type \texttt{Open} and is constructed as the pair \(\langle\texttt{lenL1},\texttt{marks\_all}\rangle\). The endpoint imports \texttt{P51.FinalN}, \texttt{P51.Len4} and \texttt{P51.KCz}. This records the actual last step of the proof; the top-level files alone do not establish a detailed correspondence between the underlying formal lemmas and the historical informal argument.

\subsection{Alignment with Formal Conjectures}
The companion file \sourcefile{FC.lean} imports the published endpoint and the Formal Conjectures problem module \cite{fc}. It defines \texttt{P51.FC.five\_one} and \texttt{P51.FC.five\_two}, respectively, with the types of the two upstream conjectures, using Lean's \texttt{type\_of\%} notation, and supplies the corresponding endpoint theorem as each proof term. This directly addresses the statement-matching issue rather than relying on the similarity of informal statements. The reported checks of these declarations are in \sourcefile{REBUILD.txt} and \sourcefile{axioms.txt}; those files report successful proofs in the upstream vocabulary, not an endorsement by the Formal Conjectures maintainers. The announcement is issue \#12042 \cite{issue}; at the time of writing, the upstream statements are still marked research open.

\section{Mathematical strategy}

The following account is based on the fourth version of the informal argument, dated 22 December 2026, preserved as \sourcefile{paper-argument.md} \cite{repo}. It is a description of the strategy used in developing the proof. The repository expressly notes that parts of that argument were replaced during formalization. Intermediate assertions, exception lists, and enumeration sizes in this section are therefore historical, not independently verified statements about the final Lean proof.

\subsection{Subcubic frames and gluing}
The draft works with finite subcubic graphs, called \emph{frames}, and relaxes the neighborhood condition at vertices of degree less than three. A good coloring uses four colors, is proper, and satisfies the two-color neighborhood condition at every degree-three vertex. This relaxation permits the use of smaller induced subgraphs and edge-cut decompositions; the local conditions at their boundary vertices are imposed when the pieces are reassembled.

For clarity, one of the elementary gluing principles underlying the reduction can be stated explicitly.

\begin{lemma}
Let $xy$ be a bridge of a connected frame. If the two components after deleting $xy$ have good colorings, then the original frame has a good coloring.
\end{lemma}
\begin{proof}
Use a common four-element palette $\pal$. If $x$ has degree three in the original frame, its two neighbors on its side have either one common color or two distinct colors. In the first case the color at $y$ must avoid both $c(x)$ and that common color; in the second it must be one of the two neighbor colors. In either case there are two permissible colors for $y$, distinct from $c(x)$. If $x$ has smaller degree, any two-element subset of $\pal\setminus\{c(x)\}$ is sufficient. The same argument holds at $y$. Choose an admissible color for each opposing endpoint. Writing $t$ for a color allowed at $y$ by $x$, and $s$ for a color allowed at $x$ by $y$, permute the palette on the $y$-side to send $(s,c(y))$ to $(c(x),t)$. Both ends are now proper and satisfy each required neighborhood condition. All other vertices retain their conditions.
\end{proof}

Removing all bridges leaves singleton vertices or 2-connected blocks in a connected subcubic graph: a cut vertex of degree at most three must have only one edge to some component after its deletion, producing a bridge. Moreover, the restriction of any original homogeneous coloring satisfies the frame condition at the vertices remaining of degree three.

The draft's common reduction, denoted $B'$, seeks to show that every 2-connected frame has a good coloring except for a finite family of frames that admit no such coloring even with unrestricted palettes. The draft enumerates eight candidate exceptional frames. If this intermediate classification holds, the bridge lemma gives the four-color theorem by avoiding those exceptional blocks whenever an unrestricted coloring exists. Applied directly to a connected bridgeless cubic graph, it also yields bounded order for any obstruction. This explains why the two apparently different conjectures can be treated together.

\subsection{The minimal obstruction and marked graphs}
The draft reduces a smallest offending frame by studying two-edge cuts, using compatibility of boundary states and contracting paths with internal vertices of degree two. Its next objective is to pass to a simple 3-connected cubic graph $K$, ruling out subdivided edges via coloring and finite checks. Subsequent small-cut arguments aim to constrain nontrivial three-edge cuts to triangles and to eliminate most small four-edge-cut configurations. At a cut with distinct port vertices, a boundary state specifies the exterior color at each port and the two permitted colors at its interior neighbor. A piece is universal if it can be colored consistently with every such state. If a piece accepts every state accepted by a smaller replacement, a suitable coloring of the smaller graph can be extended across the original piece. The draft uses finite boundary tables to justify these comparisons, including special cases where the replacement is itself an exceptional frame.

For the extension argument, regard the four colors as $\F\cup\{\infty\}$. An auxiliary marked graph $W$ is subcubic; a vertex of degree $d$ has $3-d$ marks representing fixed outside neighbors of color $\infty$. Its coloring must be proper, the marked vertices must avoid $\infty$ themselves, and the two-color condition counts both real and marked neighbors. Three finite colors $a,b,c\in\F$ contain exactly two distinct values precisely when
\[
 a+b+c\ne 0\quad\text{in }\F.
\]
In fact, both a constant triple and a triple of pairwise distinct elements have sum zero, while a triple with exactly two distinct entries has nonzero sum. This identity makes several boundary-extension tests especially simple.

For a vertex subset $X\subseteq V(W)$, put
\[
 \partial_W(X)=3|X|-2|E(W[X])|.
\]
This counts the edges from $X$ to its complement together with the marks at vertices of $X$. The draft uses a cut condition (P3) requiring $\partial_W(X)\ge3$ whenever $X$ is proper and contains a cycle. It introduces two interrelated structural results: KC, describing obstructing 2-connected marked graphs under P3, and ST, combining marked-block information along the tree formed by deleting bridges. Odd cycles and certain subdivided cubic multigraphs are among the obstructions in KC. Reducing long threads through parity-dependent boundary relations makes the marked-block analysis finite in the relevant cases. ST records the admissibility of attached pieces through a small number of labels, distinguishing whether a piece can be colored with its attachment treated as an infinite-color mark, whether its root can be given a finite color with the root condition relaxed, or neither. This permits the remainder of a partially colored graph to be analyzed by its blocks rather than as one large search space.

\subsection{Completable regions and even cycles}
In the draft a \emph{start} in $K$ consists of disjoint sets $T,I$, not both empty, where $I$ is independent and every edge leaving $R=T\cup I$ has its endpoint in $R$ in $I$. Boundary vertices in $I$ are assigned color $\infty$. A region is completable when all assignments of finite colors to its exterior neighbors can be extended inside $R$, satisfying the required conditions there. Delete $R$ and replace each incident edge at the exterior by a mark. If each resulting marked component has a good coloring, their colorings and the completion of $R$ together give a good coloring of $K$.

The aim is to find such a region around a shortest even cycle. Every nonempty finite cubic simple graph has an even cycle: the three neighbors of an endpoint of a longest path occur on that path; two have positions of the same parity, and joining the subpath between those two vertices to the endpoint closes an even cycle.

The historical argument splits according to the length $L$ of a shortest even cycle, treating $L=4,6,8,10$ by certificate searches and longer cycles by a combination of finite cases and structural arguments, with separate analyses for graphs with and without triangles. In the longer-cycle argument without triangles, the draft describes patterns of vertices on the even cycle and selected neighbors off it, with short connecting paths restricting the admissible patterns. In the case with triangles, it instead considers a shortest cycle longer than three that meets a triangle, using the triangle to allow extension for either parity. In each case the goal is to either complete a region directly or derive a configuration incompatible with the assumed minimal obstruction. Thus the cycle analysis is intended to exhaust the possible counterexamples.

\section{Finite searches and proof certificates}

The computational component of the historical strategy is not a test of cubic graphs only up to some fixed size; such a test would not prove either conjecture. Instead, it analyzes local configurations, boundary compatibility, and the possible failures of extension in an otherwise arbitrary putative counterexample. In particular, as described in Sections~7--9 of the draft, a search state $P$ is a partially specified subcubic graph in which vertices of degree less than three may still have edges to be exposed. A chosen set of vertices determines a candidate completable region. When an extension of that region is impossible, the obstruction information from marked graphs is used to enumerate successor states describing possible ways the extension could fail.

The proof obligation for an individual state has the following logical form: under the structural hypotheses on $K$, if $K$ contains $P$, either $K$ is colorable or it contains one of a finite family of successor configurations. A successor can be dismissed by a structural contradiction or a complete coloring, or by reducing it to a state already certified to imply colorability. This is useful only if the successor list is exhaustive and the dependency relation is well founded. A search can discover the states and their candidate dependencies; a certificate checker must justify coverage and the dependency order. The draft describes checking these obligations by enumerating possible closure failures and marked obstructions, and verifying that every branch is dismissed or covered by an already settled state.

The large searches in the draft included state lists for the four short even-cycle lengths, as well as finite boundary-state tables for small cuts and marked graphs. The fourth draft reports, for the cycle lengths $4,6,8,10$, lists of $40{,}716$, $25{,}666$, $120{,}232$ and $585$ steps, respectively. These figures characterize the historical search, not counts of final Lean theorems or certificates; even the older length-ten list used in a preliminary Lean check had a different number of steps. The draft records defects found in some early enumerations, their reported repairs, and checks by separate AI-generated programs. Such checks are distinct from a complete final formal proof.

The released archive contains 8,870 Lean source files, of which the repository describes most as machine-written certificates. The final declarations and their reported axiom audits are the basis for the results stated here. The precise implementation and proof terms of the released certificates, rather than the older search output, determine what the kernel has checked. The archive was not unpacked or rebuilt in preparing this account, and no specific historical certificate count is identified with the final development.

\section{Verification, availability, and contributions}

\subsection{Reported verification}
The record \sourcefile{REBUILD.txt} reports a clean rebuild from the released source archive, completed at 00:30 UTC on 25 December 2026 (24 December in Chicago). It records Lean 4.34.1 and Mathlib v4.34.1, compilation on nine cloud machines, matching source checksums for all 8,870 files against the recorded manifest, and no remaining compilation failures, with out-of-memory jobs retried using more memory. Of the compiled \texttt{.olean} files compared with the first build, 8,643 were byte-identical and 227 differed; the record notes edits to some shared sources between builds.

The published outputs of Lean's \texttt{\#print axioms} for all four endpoints (the two \texttt{P51} declarations and their two \texttt{P51.FC} counterparts) are the same three axioms:
\[
 \texttt{propext},\qquad
 \texttt{Classical.choice},\qquad
 \texttt{Quot.sound}.
\]
These are the standard axioms for classical mathematics in Lean. The displayed output does not include \texttt{sorryAx}, an axiom introduced for a missing proof, or project-specific axioms. The README also reports that the sources contain neither \texttt{sorry} nor \texttt{native\_decide} and do not add axioms. The assertion about the dependencies is supported by the published audit; this paper does not claim a fresh scan of all 8,870 sources.

\subsection{Artifact access and reproduction}
The software release, version 1.0.0, is preserved on Zenodo \cite{archive}; the live GitHub repository \cite{repo} contains the endpoint statements, historical argument and build records. The relevant entry points are summarized below.
\begin{center}
\small
\begin{tabular}{@{}p{0.28\linewidth}p{0.66\linewidth}@{}}
\textbf{Artifact} & \textbf{Purpose}\\
\hline
\sourcefile{Final.lean} & Final theorem declarations and last assembly step.\\
\sourcefile{FC.lean} & Proof terms at the Formal Conjectures theorem types.\\
\sourcefile{paper-argument.md} & Historical mathematical strategy, version 4.\\
\sourcefile{REBUILD.txt}, \sourcefile{axioms.txt} & Reported compilation and axiom-audit results.\\
\sourcefile{README.md}, \sourcefile{verify.sh} & Reproduction requirements and build script.\\
\texttt{p51-sources.tar.xz} & Complete Lean source package with certificates.\\
\texttt{p51-sources.sha256} & Published SHA-256 checksum of that archive.\\
\end{tabular}
\end{center}

The archive is approximately 340 MB compressed and 2.2 GB unpacked. Its published SHA-256 checksum is
\begin{center}
\small\ttfamily
963a863a3563f360994af1d4a3e3479706d5379836b41f2d5971ee0a3dd70788
\end{center}
The README specifies 64-bit Linux, approximately 60 GB of disk, at least 16 GB of RAM, and at least 140 processor hours for a build. It documents the command
\begin{center}
\small\verb|bash verify.sh p51-sources.tar.xz build|
\end{center}
as the intended standalone procedure. The recorded full rebuild instead used separate scripts on nine cloud machines; the packaged script itself is reported to have undergone only setup and small trial builds. \texttt{FC.lean} requires the Formal Conjectures repository and is not built by that script. These distinctions matter for reproduction.

\subsection{Provenance and verification status}
August Norman directed the project and released the artifacts. Anthropic's Claude generated the mathematical argument, search programs and Lean formalization, and performed the reported cloud-machine rebuild. Astra 6.3, a second AI model, reviewed the informal argument, identified gaps and enumeration issues, and contributed to its mathematics, including part of the long-cycle case. This accompanying manuscript was drafted with ChatGPT from the public artifacts. These are disclosures of AI use, not human or independent verification. As of the release, the project reported no known independent full rebuild and no human mathematical review of the informal argument; the Formal Conjectures issue \cite{issue} is an announcement, not a peer-reviewed publication or independent certification.

\section*{Conclusion}
The formal endpoint statements give affirmative answers to Problems 5.1 and 5.2 of Lu\v{z}ar and Sot\'ak. Their mathematical content is a conditional four-color theorem valid for every finite cubic graph and an existential order bound for connected bridgeless obstructions. The accompanying release makes the proof and reported checks available for examination. The claim rests on the released Lean proof and its reported kernel verification, not on the historical draft's stronger numerical bound or on human review.

\end{document}